\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=6.25in,textheight=9in,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{microtype}
\usepackage[hidelinks,unicode]{hyperref}
\hypersetup{
  pdftitle={Five groups of odd order and a central Picard class of their common integral group ring},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Classification of linear twists, uniform denominators and central Picard torsion}
}
\numberwithin{equation}{section}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Xtil}{\widetilde{X}}
\newcommand{\Zd}{Z_{\Delta}}
\newcommand{\calA}{\mathcal{A}}
\newcommand{\calF}{\mathcal{F}}
\newcommand{\avg}[1]{\widehat{#1}}
\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\Picent}{Picent}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Alt}{Alt}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\id}{id}

\title{Five groups of odd order and a central Picard class\\
       of their common integral group ring}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{January 1, 2027}

\begin{document}
\maketitle

\begin{abstract}
An alternating form on \(\F_{25}\) classifies all \(625\) linear twists
in a family of groups of order \(5^{11}\cdot149^{150}\cdot199^{150}\).
The five isomorphism types have a common integral group ring \(\Z G\).
We adapt the elementary approximation of Garc\'{\i}a-Lucas to two
normal factors. To compare the two localized isomorphisms, we correct
a central commutator where the stabilizers project onto the same line.
A common denominator for all products of the square-zero terms makes
precision \(150\) sufficient for integral descent. Changing the
distinguished prime in the same construction gives a class of exact
order five in \(\Picent(\Z G)\).
\end{abstract}

\section{Five isomorphism types and a common ring}\label{sec:intro}

When two actions define a semidirect product, a change of generators
that absorbs a twist in one action may disturb the other. We study a
family in which a single alternating form measures this obstruction.
It distinguishes five isomorphism types of groups. We show how the
obstruction disappears in the integral group ring and how the same
construction produces torsion in its central Picard group.

Diego Garc\'{\i}a-Lucas constructed odd-order counterexamples to the
integral group ring isomorphism problem. For every pair of distinct
odd primes \(p,q\), he obtained \(p\) pairwise non-isomorphic,
directly indecomposable groups of order \(p^a q^b\) with isomorphic
integral group rings~\cite[Theorem~A]{GarciaLucas}.
These families already include sets of five. For \(p=5\) and either
\(q=149\) or \(q=199\), his formula gives order \(5^{14}q^{160}\),
since the congruence \(q\equiv-1\pmod{25}\) gives multiplicative
order two.
We use his method of scaling all the elementary factors by a single
Chinese remainder scalar~\cite[Lemmas~2.3--2.4]{GarciaLucas}.
Our three-prime family admits a classification of all the linear
twists and a precision bound independent of the number of factors.
We give a self-contained proof.

\begin{mainthm}\label{thm:main}
There are explicit finite groups \(G,H\) of odd order with
\[
  |G|=|H|=5^{11}\cdot149^{150}\cdot199^{150},\qquad
  G\not\simeq H,\qquad \Z G\simeq\Z H .
\]
More precisely, put \(k=\F_5\), \(E=k[\omega]\) with \(\omega^2=2\), and
\(f(x)=\omega x^5\). For the groups \(G_F\) of
Sections~\ref{sec:base} and~\ref{sec:factors}, indexed by
\(F\in\End_k(E)\), the following assertions hold.
\begin{enumerate}
\item Write \(\tr=\tr_{E/k}\) and
\(\partial F(x,y)=\tr(xF(y)-yF(x))\). Then
\[
       G_F\simeq G_{F'}\quad\Longleftrightarrow\quad
       \partial F=\partial F'.
\]
The five groups \(G_{tf}\), \(t\in k\), represent the five distinct
isomorphism types. In particular \(G=G_0\) and \(H=G_f\) are non-isomorphic.
\item Take any integer \(a\ge150\). For every \(F\) there is an
augmentation-preserving isomorphism
\[
  \Phi_F\colon\Z G_F\xrightarrow{\ \sim\ }\Z G,\qquad
  h\longmapsto u_a\calF_B(h)u_a^{-1},\qquad
  u_a=\prod_j(1+d_a n_j).
\]
The map \(\calF_B\) is defined over \(\Z[1/199]\), the \(n_j\in\Q G\)
are square-zero elements, and \(d_a=d_a(199)\) is the least nonnegative
integer congruent to \(1\) modulo \(199^a\) and \(0\) modulo \(5^a\)
and \(149^a\). The precision bound is sufficient, with no claim of
minimality.
\item For \(F=f\) and \(a=150\), take \(d_a=d_a(5)\) to be the least
nonnegative integer congruent to \(1\) modulo \(5^a\) and \(0\)
modulo \(149^a\) and \(199^a\). The regular bimodule with
right action twisted by \(\Ad(u_a)\) represents an element of exact
order five in \(\Picent(\Z G)\). It remains nontrivial over \(\Z_5\)
and becomes trivial over \(\Z_p\) at every other prime \(p\).
\end{enumerate}
\end{mainthm}

Here \(\Z_p\) denotes the \(p\)-adic integers. Augmentation sends
\(\sum_s a_s s\) to \(\sum_s a_s\). A \emph{normalized group basis}
is a subgroup of the units of augmentation one that is a basis over the
coefficient ring. Thus \(\Phi_f(H)\) is a normalized group basis of
\(\Z G\). In fact any integral group ring isomorphism with source
group of odd order preserves augmentation. Its composite with the
target augmentation sends each group element to \(1\), since
\(\Z^\times=\{\pm1\}\).

\subsection{Background}
Higman asked whether non-isomorphic groups could have isomorphic
integral group rings~\cite[p.~20]{HigmanThesis}. For finite abelian
groups his description of torsion units recovers the group from its
ring~\cite[Theorem~3, p.~237]{Higman}. Roggenkamp and Scott proved
conjugacy of normalized group bases in the \(p\)-adic group ring of
a finite \(p\)-group~\cite{RS}. Their announcement states both
this result and the positive answer to the integral problem for
finite nilpotent groups~\cite[Theorems~1.3 and~1.5]{RSnil}.
Hertweck's counterexamples of order
\(2^{21}\cdot97^{28}\)~\cite[Theorem~B]{Hertweck} rely on a
subgroup \(J\) and a unit of \(\Z J\) normalizing \(J\) and
inducing an outer automorphism of \(J\).

For groups of odd order, Jackowski and Marciniak's normalizer
theorem~\cite[Theorems~3.4 and~3.6]{JM} rules out this step.
We give the odd-order argument in Section~\ref{sec:normalizer}.
Margolis and del R\'{\i}o singled out the odd-order case of the
isomorphism problem in their survey~\cite[Problem~1(1), p.~14]{MdR}.

Hertweck's later analysis suggests a way around this obstruction.
Over a semilocal Dedekind ring he combines augmentation-preserving
local isomorphisms that agree up to inner automorphisms over the
fraction field~\cite[Proposition~1.6]{Hertweck2004}. His
Theorem~3.1 gives non-isomorphic groups of order \(2^{20}17^{28}\)
with isomorphic group rings over the semilocalization of \(\Z\) at
\(\{2,17\}\). For an arbitrary prime \(p\), his Example~4.1 constructs
a class-preserving automorphism of a quotient of a \(p\)-group which
lifts modulo selected central subgroups but fails to lift to the group.
Remark~4.2 proposes combining this obstruction with a class-two
\(q\)-group and controlling the inertia groups of rational central
idempotents~\cite{Hertweck2004}.

\subsection{How the obstruction disappears in the ring}
There is a common Sylow \(5\)-subgroup \(P\) with a two-dimensional
quotient \(X=E^+\). The actions of \(P\) on the other two Sylow
subgroups \(A,B\) factor through two copies of a group \(Q\). A
translation by \(F\) twists the second action. The last
nonzero term of the lower central series of \(P\) imposes a symmetry
condition on the difference of two translations. The commutators in
\(A\) and \(B\) ensure that a change of generators cannot erase the
alternating part of this difference. Each action alone would allow all
twists to be absorbed. The restriction comes from having to realize
both changes by the same automorphism of \(P\).

In the group algebra, a fifth-power relation restricts the images in
\(X\) of stabilizers of certain central idempotents to lines or zero.
On a line any \(F\) agrees with a multiplication \(x\mapsto cx\).
This gives two isomorphisms \(\calF_A,\calF_B\), each requiring the
inversion of only one prime. To compare them we must correct a central
commutator when the two lines coincide: a group element adjusts the
commutator while a permutation of explicit matrix units restores the
coefficient action. The diagonal entries obtained
by transport around each orbit multiply to one, which permits
factorization inside \(\Q G\). Every word in the resulting \(n_j\)
has the same denominator bound, regardless of length or order.
Thus a single choice of precision controls both the product and its
inverse and gives a generator for the comparison lattice over \(\Z G\).

We use \([s,t]=sts^{-1}t^{-1}\) and \(\Ad(s)(t)=sts^{-1}\).
Actions are on the left, with the rightmost map applied first.
An abelian coordinate group is written additively within itself and
multiplicatively in products with other groups. For a subgroup \(U\)
we put \(\avg{U}=|U|^{-1}\sum_{u\in U}u\) whenever the denominator
is invertible. All finite calculations needed in the proof are given
below. The accompanying program provides independent checks of
selected identities.

\section{The common Sylow subgroup}\label{sec:base}

\subsection{\texorpdfstring{T\kern0.04em r}{Tr}ace and fifth powers}
In the basis \(1,\omega\) of \(E\), Frobenius sends \(\omega\) to
\(-\omega\). The trace pairing \(\langle x,y\rangle=\tr(xy)\) has
matrix \(\diag(2,4)\) over \(k\). We shall use both its nondegeneracy
and the stronger fact
\begin{equation}\label{eq:anis}
  \tr(x^2)=2(a^2+2b^2)\ne0
       \quad\text{if }0\ne x=a+b\omega .
\end{equation}
Indeed \(-2\) is a nonsquare in \(k\). Field multiplications are
self-adjoint for this pairing, whereas
\begin{equation}\label{eq:test-f}
   \partial f(1,\omega)
   =\tr\big(f(\omega)-\omega f(1)\big)=\tr(-4)=2.
\end{equation}

Let \(\Xtil={(\Z/25\Z)}^2\) with reduction \(v\mapsto\bar v\in X=E^+\)
in the indicated basis. Form the elementary abelian group
\[
 M=Y_A(E)\oplus Y_B(E)\oplus Z_A(E)\oplus Z_B(E)\oplus D(k).
\]
Write \(\Zd(z)=Z_A(z)+Z_B(z)\).
The letters \(Y_i,Z_i,D\) denote inclusions of the coordinate spaces.
Put \(\eta_A=1,\ \eta_B=-1\). Define \(N_x\in\End_k(M)\) for \(x\in X\)
by
\[
  N_x Y_i(y)=Z_i(xy),\qquad
  N_x Z_i(z)=D(\eta_i\tr(xz)),\qquad N_x D(d)=0 .
\]
These operators are linear in \(x\). Since
\(N_x N_y Y_i(b)=D(\eta_i\tr(xyb))\) and the double products kill
the other coordinates, they commute and all triple products vanish.
It follows by multiplication that
\[
       T_x=1+N_x+\tfrac12 N_x^2,\qquad T_x T_y=T_{x+y}.
\]
We use \(v\mapsto T_{\bar v}\) to form \(M\rtimes\Xtil\), writing \(t(v)\)
for the copy of \(v\). Define \(P\) by imposing
\begin{equation}\label{eq:carry}
                         t(5v)=\Zd(\bar v).
\end{equation}
The elements \(t(5v)\Zd(-\bar v)\) form a central group of order \(25\),
since \(T_x\) fixes the diagonal pointwise. The second-coordinate
projection maps this subgroup bijectively onto \(5\Xtil\).
Its kernel is therefore trivial, so \(M\) embeds in \(P\) and
\[
              |P|=5^9\cdot5^4/5^2=5^{11},\qquad P/M=X .
\]
Write \(x(s)\) for the image of \(s\) in \(X\). Using representatives
of \(X\) in \(\Xtil\) gives unique expressions \(t(v)m\) with \(m\in M\).
Before reducing the first coordinate, multiplication reads
\begin{equation}\label{eq:productP}
 (t(v)m)(t(v')m')=t(v+v')\big(T_{-\bar v'}m+m'\big).
\end{equation}

\begin{lemma}\label{lem:p}
For \(s\in P\) one has
\[
 s^5=\Zd(x(s)),\quad
 [P,P]=Z_A(E)+Z_B(E)+D(k),\quad [P,[P,P]]=D(k).
\]
\end{lemma}
\begin{proof}
For \(s=t(v)m\) the contribution of \(m\) to \(s^5\) is
\(\sum_{j=0}^4 T_{-j\bar v}m=0\), since the sums of \(1,j,j^2\) all
vanish in \(k\). The fifth-power formula follows from~\eqref{eq:carry}.
The commutators with \(Z_i(z)\)
give all of \(D(k)\). Modulo \(D(k)\), those with \(Y_i(y)\) give
\(Z_i(\bar v y)\), and the quotient by the three indicated coordinates
is abelian. Commuting once more gives precisely \(D(k)\).
\end{proof}

\subsection{\texorpdfstring{T\kern0.04em w}{Tw}o projections and a diagonal translation}
Let \(Q\) be given by the same construction with one copy each of
\(Y(E),Z(E)\) and with \(D\) omitted. Thus \(t\) is additive, \(Y,Z\)
are commuting additive groups, \(Z(E)\) is central, and
\begin{equation}\label{eq:q}
  t(5v)=Z(\bar v),\qquad
  t(v)Y(y){t(v)}^{-1}=Y(y)Z(\bar v y).
\end{equation}
This semidirect product followed by a central quotient has order
\(5^6\). The two epimorphisms
\(\pi_i\colon P\to Q\) retain \(t,Y_i,Z_i\) and kill \(Y_j,Z_j,D\)
for \(j\ne i\). We also use \(x\colon Q\to X\) for the common
quotient map, so \(x(\pi_i s)=x(s)\) and \(q^5=Z(x(q))\).

For \(F\in\End_k(E)\) define
\begin{equation}\label{eq:twists}
  \alpha_F(s)=s\Zd(F(x(s))),\qquad
  \tau_F(q)=qZ(F(x(q))).
\end{equation}
These central translations add under composition and do not change
\(x\). They are automorphisms with inverses indexed by \(-F\), and
\(\pi_i\alpha_F=\tau_F\pi_i\). We abbreviate \(\alpha_f\) to \(\alpha\).

For \(c\in E\) write \(g_i(c)=Y_i(-c)\) and
\(\delta_c=\Ad(g_B(c))\). Subtracting \(Y_i(-c)\) from
\(T_{-x}Y_i(-c)\) in~\eqref{eq:productP}, with \(x=x(s)\), gives
\begin{align}
 s^{-1}\Ad(g_i(c))(s)
    &=Z_i(cx)D\big(-\tfrac{\eta_i}{2}\tr(cx^2)\big),
       \label{eq:single}\\
 \Ad(g_A(c)g_B(c))(s)&=s\Zd(cx).                  \label{eq:double}
\end{align}
Thus \(\alpha_F\) preserves every conjugacy class. The conjugator
may depend on the element. For \(x\ne0\) we take \(c=F(x)/x\),
and for \(x=0\) we take \(c=0\). An inner automorphism
of \(Q\) must send all \(t(v)\) to \(t(v)Z(c\bar v)\) for a
\emph{single} \(c\), by~\eqref{eq:q}. If \(\alpha\) were inner,
so would be \(\tau_f\), contradicting~\eqref{eq:test-f}.
Thus \(\alpha\) is class-preserving, outer and of order five.

\section{The two normal factors and the family}\label{sec:factors}

\subsection{Three representations over each coefficient field}
Set \(\ell_A=149\) and \(\ell_B=199\). For each \(\ell\) in this pair
put \(K=\F_\ell[j]\), \(j^2=d\). The following table gives \(d\), a
primitive \(25\)th root \(\xi\), and powers used to check its order.
An entry \((a,b)\) stands for \(a+bj\).
\[
\begin{array}{ccccccc}
\toprule
 \ell & d & \xi & \xi^2 &\xi^5=\zeta &\zeta^2 & \zeta^4\\
\midrule
149&2&(10,71)&(50,79)&(54,41)&(20,107)&(54,108)\\
199&3&(28,96)&(174,3)&(130,85)&(168,11)&(130,114)\\
\bottomrule
\end{array}
\]
The primes are checked by trial division through \(13\). Squaring
gives \(2^{74}\equiv-1\bmod149\) and \(3^{99}\equiv-1\bmod199\), so
both fields have degree two. The entries follow by the product rule
\((a,b)(c,h)=(ac+dbh,ah+bc)\), which also gives
\(\zeta\zeta^4=1\). Since \(\zeta\ne1\) and \(\ell\equiv-1\bmod25\),
we have \(\xi^\ell=\xi^{-1}\) and \(K=\F_\ell(\zeta)\).

In \(E\), fix the labels
\[
         \lambda=1,\qquad \mu=2+\omega,\qquad
         \nu=\lambda+\mu=3+\omega .
\]
For \(v=(a,b)\in\Xtil\) let
\[
  \theta_\lambda(v)=\xi^{2a},\qquad
  \theta_\mu(v)=\xi^{4a+4b},\qquad
  \theta_\nu=\theta_\lambda\theta_\mu .
\]
Each satisfies
\(\theta_\rho(5v)=\zeta^{\tr(\rho\bar v)}\). We identify \(k\) with
the exponents modulo five. Let \(U_\rho\) have \(K\)-basis
\({(e_{\rho,u})}_{u\in E}\) and define
\begin{equation}\label{eq:rep}
\begin{aligned}
 t(v)e_{\rho,u}&=\theta_\rho(v)e_{\rho,u+\bar v},\\
 Y(y)e_{\rho,u}&=\zeta^{-\tr(\rho u y)}e_{\rho,u},\\
 Z(z)e_{\rho,u}&=\zeta^{\tr(\rho z)}e_{\rho,u}.
\end{aligned}
\end{equation}
The fifth power of the first operator gives the last one at
\(z=\bar v\). Conjugating the second by the first replaces \(u\) by
\(u-\bar v\) in its exponent. The operators therefore satisfy~\eqref{eq:q}.

The action on \(V=U_\lambda\oplus U_\mu\) is faithful. An element of
the kernel must have zero shift, so by~\eqref{eq:q} it reduces to
\(Y(y)Z(z)\). Varying \(u\) forces \(y=0\), and the independent
functionals \(\tr(\lambda\,\cdot)\), \(\tr(\mu\,\cdot)\) force \(z=0\).

\subsection{A prescribed commutator}
Put \(W=U_\nu\). Define the \(K\)-bilinear map
\(B_0\colon U_\lambda\times U_\mu\to W\) on the basis by
\begin{equation}\label{eq:tensor}
 B_0(e_{\lambda,u},e_{\mu,v})=e_{\nu,(\lambda u+\mu v)/\nu}.
\end{equation}
Translating both indices by \(x\) translates the output index by \(x\).
The two input exponents for \(Y\) sum to the output exponent, as do
those for \(Z\). Together with the identity for \(\theta_\nu\) this
proves equivariance under \(Q\).

For \(v=(a,b)\) and \(v'=(a',b')\) in \(V\) write
\(b_C(v,v')=B_0(a,b')-B_0(a',b)\). On \(C_\ell=V\times W\) put
\begin{equation}\label{eq:C}
 (v,w)(v',w')=(v+v',w+w'+\tfrac12 b_C(v,v')) .
\end{equation}
Bilinearity gives associativity, the inverse is \((-v,-w)\), and the
commutator is \((0,b_C(v,v'))\). Since \(b_C\) is alternating,
\({(v,w)}^n=(nv,nw)\). This is a group of exponent \(\ell\).

Fixing one input of~\eqref{eq:tensor} at the basis vector of index
zero makes the map on the other input a bijection onto \(W\).
This proves surjectivity of \(b_C\). Testing a radical vector against
the two input summands separately forces each of its components to
vanish. Identifying \(W\) with the subgroup of pairs \((0,w)\), we have
\begin{equation}\label{eq:intrinsic}
        Z(C_\ell)=C_\ell'=W,\qquad C_\ell/W=V .
\end{equation}
Thus every group automorphism induces \(\F_\ell\)-linear maps on
\(V,W\) preserving the commutator. The operators in~\eqref{eq:rep}
give a faithful action \(\rho_\ell\colon Q\to\Aut(C_\ell)\).
There are \(75\) coordinates over \(K\), so \(|C_\ell|=\ell^{150}\).

\subsection{The semidirect products}
Set \(A=C_{149},\ B=C_{199},\ N=A\times B\). On the set \(N\times P\)
use the semidirect product with action
\begin{equation}\label{eq:family}
 \begin{aligned}
     G_F&=N\rtimes P,\\
     s\cdot_F(a,b)&=
       \big(\rho_{149}(\pi_A s)a,\ \rho_{199}(\tau_F\pi_B s)b\big).
 \end{aligned}
\end{equation}
In particular the multiplication is
\((n,s)(n',s')=(n(s\cdot_F n'),ss')\). This specifies \(G_F\)
without any choice of extensions. The three factor orders give the
odd order in Theorem~\ref{thm:main}. Below we suppress \(\rho_\ell\)
when referring to the action of \(Q\) on its designated factor.

\section{Classification of the twists}\label{sec:classify}

Hertweck's pullback criterion~\cite[Lemma~16.14]{Hertweck2004}
suggests how to test a single twist. Suppose a pullback
of two surjections onto a common quotient has the property that
every surjection from it to either factor has the same kernel as
the corresponding projection. Twisting the first map by \(\sigma\)
preserves the isomorphism type precisely when automorphisms of
the two factors induce automorphisms \(\ell_1,\ell_2\) on the quotient with
\(\sigma\ell_1=\ell_2\) in our left-action convention.
Garc\'{\i}a-Lucas uses this principle for a single normal \(q\)-group
in~\cite[Proposition~5.1]{GarciaLucas}. Here each \(C_{\ell_i}\rtimes P\)
is a pullback of \(C_{\ell_i}\rtimes Q\to Q\) along \(\pi_A\) or
\(\tau_F\pi_B\), respectively. We identify the two kernels directly
from the actions. The key restriction is that one automorphism of the
complement must respect both kernels at once.

Put \(U=F'-F\). We first lift a self-adjoint \(U\), then show that every
group isomorphism imposes exactly this symmetry.

\begin{lemma}\label{lem:lift}
If \(\partial U=0\), there is an automorphism \(\gamma_U\) of \(P\)
such that \(\pi_A\gamma_U=\pi_A\) and
\(\pi_B\gamma_U=\tau_U\pi_B\). It gives \(G_{F'}\simeq G_F\).
\end{lemma}
\begin{proof}
Fix \(M\) pointwise and prescribe, for \(x=\bar v\),
\begin{equation}\label{eq:lift}
  \gamma_U(t(v))=t(v)Z_B(U(x))
                 D\big(\tfrac12\tr(xU(x))\big).
\end{equation}
In~\eqref{eq:productP} the operation \(T_{-y}\) on \(Z_B(U(x))\)
contributes \(+\tr(yU(x))\) to the last coordinate. This equals
\(\tfrac12\tr(xU(y)+yU(x))\) by symmetry, precisely the polarization
of the quadratic term in~\eqref{eq:lift}. Thus the new lifts are
additive in \(v\). They satisfy~\eqref{eq:carry} and act on \(M\)
as before. The inverse is \(\gamma_{-U}\). The projections follow
from the formula, and \(\tau_F\tau_U=\tau_{F'}\) shows that the
identity on \(N\) and \(\gamma_U\) on \(P\) give the claimed
isomorphism in the indicated direction.
\end{proof}

\subsection{Restrictions on the common quotient}
For the converse, suppose that \(\varphi\colon G_F\to G_{F'}\) is
an arbitrary isomorphism, in the direction opposite to that of
Lemma~\ref{lem:lift}.
The unique Sylow subgroups \(A,B\) for their respective primes are
preserved. We may conjugate the image of \(P\) to \(P\). Indeed
\(\varphi(P)\) acts on the left cosets of \(P\) in \(G_{F'}\), whose
number is prime to five, so some orbit is a point. Write
\(\gamma=\varphi|_P\) after this adjustment.

By faithfulness, the centralizers in \(P\) of \(A,B\) in either group
are \(\ker\pi_A,\ker\pi_B\). Hence \(\gamma\) preserves both kernels
and induces \(\beta_i\in\Aut(Q)\) with \(\pi_i\gamma=\beta_i\pi_i\).
Conjugation by \(\varphi|_A,\varphi|_B\) on the two copies of
\(\rho_\ell(Q)\) must induce, respectively,
\begin{equation}\label{eq:realize}
           \beta_A,\qquad \tau_{F'}\beta_B\tau_F^{-1}.
\end{equation}
We call such an automorphism of \(Q\) \emph{realized} on \(C_\ell\).
The two tests in~\eqref{eq:realize} are coupled. Both \(\beta_A\)
and \(\beta_B\) must come from a single \(\gamma\), which also acts
on the intersection of the kernels. The last commutator takes values
in this intersection and forces the difference of the two linear
parts to be self-adjoint.

\begin{lemma}\label{lem:sign}
The map of \(X\) induced by \(\gamma\) is \(T=\epsilon\id_X\) for
\(\epsilon\in\{1,-1\}\). For some \(b_i\in E\) and \(k\)-linear forms
\(l_i,m_i\) on \(E\),
\[
 \begin{aligned}
  \gamma Z_i(z)&=Z_i(\epsilon z)+D(l_i(z)),\\
  \gamma Y_i(y)&=Y_i(y)+Z_i(b_i y)+D(m_i(y)).
 \end{aligned}
\]
\end{lemma}
\begin{proof}
The kernels have product \(M\) and intersection \(D(k)\).
Consequently \(\gamma\) induces \(T\in\GL_k(X)\) and acts linearly
on \(M\). Conjugation on \(M\) gives \(\gamma T_x=T_{Tx}\gamma\).
Using \(N_x=(T_x-1)-{(T_x-1)}^2/2\), we obtain
\begin{equation}\label{eq:intertwine-N}
                   \gamma N_x=N_{Tx}\gamma .
\end{equation}
For \(j\ne i\), the images of \(\ker\pi_j=Y_i(E)+Z_i(E)+D(k)\)
under the \(N_x\) span \(Z_i(E)+D(k)\), which is therefore
\(\gamma\)-invariant. By Lemma~\ref{lem:p},
\(\gamma\Zd(z)=\Zd(Tz)\). Comparing the two coordinates gives
\[
 \begin{aligned}
 \gamma Z_i(z)&=Z_i(Tz)+D(l_i(z)),\\
 \gamma Y_i(y)&=Y_i(S_i y)+Z_i(L_i y)+D(m_i(y))
 \end{aligned}
\]
for linear maps \(S_i,L_i,l_i,m_i\). Applying~\eqref{eq:intertwine-N} to \(Y_i(y)\) yields
\begin{equation}\label{eq:semi}
 T(xy)=(Tx)(S_i y),\qquad
 l_i(xy)=\eta_i\tr((Tx)L_i y).
\end{equation}
Set \(a=T(1)\). The first equation gives \(S_i y=T(y)/a\), and
\(T/a\) is additive, multiplicative and unital. Thus \(T=a\sigma\)
where \(\sigma\) is the identity or Frobenius on \(E\), as follows
also by considering the two possible images of \(\omega\).

Consider now the intrinsic quotient \(V\) in~\eqref{eq:intrinsic}.
On extending scalars from \(\F_\ell\) to \(K\), the labels of its
\(Z(E)\)-characters are
\[
              \{\lambda,-\lambda,\mu,-\mu\}.
\]
Indeed \(K\otimes_{\F_\ell}K\to K\times K\),
\(a_1\otimes a_2\mapsto(a_1a_2,a_1a_2^\ell)\), is an isomorphism
by evaluating on \(1,j\) in the second factor. The second character
on each summand therefore has the negative label.
Both maps in~\eqref{eq:realize} act on \(Z(E)\) by \(T\).
Consequently pullback on characters permutes these four labels. By
trace invariance its action is \(\rho\mapsto\sigma^{-1}(a\rho)\).

If the action interchanged the pairs \(\{\pm1\},\{\pm\mu\}\),
the ratio of the images of \(\mu\) and \(1\) would be the reciprocal
of the original ratio up to sign. This would give
\(\mu\sigma^{-1}(\mu)=\pm1\), impossible since \(\mu^2=1+4\omega\)
and \(\mu\mu^5=2\). Thus the pairs are preserved, and the same
ratio gives \(\sigma^{-1}(\mu)=\pm\mu\).
The inequality \(2-\omega\ne\pm(2+\omega)\) excludes Frobenius,
so \(\sigma=\id\) and \(a=\epsilon=\pm1\). Hence \(S_i=\id\).
Comparing the second equation of~\eqref{eq:semi} at \((x,y)\)
and \((xy,1)\) gives \(\tr(x(L_i y-yL_i1))=0\) for every \(x\).
Thus \(L_i y=b_i y\), with \(b_i=L_i1\).
\end{proof}

\subsection{The constraint from the last commutator}
By Lemma~\ref{lem:sign}, write \(\gamma t(v)=t(\epsilon v)m(x)\), \(x=\bar v\). The factor
\(m(x)\in M\) depends only on \(x\) because replacing \(v\) by
\(v+5v'\) multiplies both lifts by \(\Zd(\epsilon\bar v')\).
Equation~\eqref{eq:productP} gives
\begin{equation}\label{eq:cocycle}
                 m(x+y)=T_{-\epsilon y}m(x)+m(y).
\end{equation}
Denote the \(Y_i,Z_i\) coordinates by \(k_i(x),w_i(x)\).
The first is additive and the second satisfies
\[
       w_i(x+y)=w_i(x)+w_i(y)-\epsilon y k_i(x).
\]
Symmetry in \(x,y\) gives \(k_i(x)=c_i x\) with \(c_i=k_i(1)\).
Adding the quadratic term \(\epsilon c_i x^2/2\) to \(w_i(x)\)
makes it additive, hence \(k\)-linear. Thus
\begin{equation}\label{eq:quadratic}
       k_i(x)=c_i x,\qquad w_i(x)=h_i(x)-\epsilon c_i x^2/2
           \quad(h_i\in\End_k(E)).
\end{equation}
In the \(D\)-coordinate the contribution in excess of \(m(x)+m(y)\)
on the right of~\eqref{eq:cocycle} is
\[
 \tr\big(-\epsilon y(w_A(x)-w_B(x))
                    +\tfrac12 y^2(c_A-c_B)x\big).
\]
After substitution from~\eqref{eq:quadratic}, the cubic term involving
\(c_A-c_B\) is the trace of \((c_A-c_B)(x^2y+xy^2)/2\).
Antisymmetrizing in \(x,y\) removes this term. Since the left side
of the cocycle equation is symmetric, the remaining alternating
part vanishes as well. Thus
\begin{equation}\label{eq:link}
                          \partial(h_A-h_B)=0.
\end{equation}

\subsection{The constraint from the other two commutators}
We normalize both realized maps in~\eqref{eq:realize} in two steps.
To remove the common sign, we first postcompose with the automorphism
\[
 t(v)\longmapsto t(\epsilon v),\qquad
 Y(y)\longmapsto Y(y),\qquad Z(z)\longmapsto Z(\epsilon z).
\]
For \(\epsilon=-1\) it is realized by the \(\F_\ell\)-linear map
\(\sum a_u e_{\rho,u}\mapsto\sum a_u^\ell e_{\rho,-u}\) on each
space. Indeed, \(\xi^\ell=\xi^{-1}\) gives the required change of
scalars in~\eqref{eq:rep}, and~\eqref{eq:tensor} gives compatibility
with the group law.

The remaining shear can be removed by an inner automorphism.
Postcomposition by \(\Ad(t(v_i))\) with \(\bar v_i=-\epsilon b_i\)
cancels the extra \(Z\)-coordinate in the image of \(Y\).
Every inner automorphism of \(Q\) is realized by the given action of \(Q\).

For the second map the contribution of the two twists before the
sign change is \(F'(\epsilon x)-\epsilon F(x)=\epsilon U(x)\).
Consequently each resulting map fixes \(Y,Z\) pointwise and has
the form
\begin{equation}\label{eq:psi}
 \begin{aligned}
 \psi(t(v))&=t(v)Y(c_i x)Z(h(x)-c_i x^2/2),\qquad x=\bar v,\\
 h(x)&=\epsilon h_i(x)+\mathbf{1}_{i=B}U(x)-\epsilon b_i c_i x.
 \end{aligned}
\end{equation}

\begin{lemma}\label{lem:tensor}
If \(\psi\) in~\eqref{eq:psi} is realized on \(C_\ell\), then
\(h\) is multiplication by an element of \(E\).
\end{lemma}
\begin{proof}
An automorphism realizing \(\psi\) induces intertwiners on \(V,W\)
by~\eqref{eq:intrinsic}. The disjoint pairs of \(Z(E)\)-characters
force the two summands of \(V\) to be preserved separately.
The realized automorphism fixes the center of the acting group
pointwise. On each space, multiplication by \(\zeta\) is the action
of a central element with parameter \(z\) satisfying \(\tr(\rho z)=1\).
The intertwiner commutes with this scalar, which generates the
coefficient field over the prime field. It is therefore \(K\)-linear.
The weights of \(Y\) on each space are distinct by nondegeneracy
of trace. Thus the three maps take the form
\(e_{\rho,u}\mapsto r_\rho(u)e_{\rho,u}\) with \(r_\rho(u)\in K^\times\).
Applying the intertwining identity for \(t(v)\) to \(e_{\rho,0}\)
gives
\begin{equation}\label{eq:r}
 \frac{r_\rho(x)}{r_\rho(0)}
       =\zeta^{\tr(\rho(h(x)-c_i x^2/2))}.
\end{equation}
Compatibility with the commutator of the two input basis vectors
in~\eqref{eq:tensor} gives the additional identity
\[
 r_\lambda(u)r_\mu(v)=r_\nu((\lambda u+\mu v)/\nu).
\]
Dividing the equality at \((u,0)\) by the one at \((-u,0)\)
cancels the even terms of~\eqref{eq:r}. Since \(2\ne0\) in \(k\)
and \(\zeta\) has order five, we obtain
\begin{equation}\label{eq:trace-test}
 \tr\big(\lambda h(u)-\nu h(\lambda u/\nu)\big)=0
                                      \quad(u\in E).
\end{equation}
Write \(h(u)=a_0u+a_1u^5\). The two maps \(u,u^5\) are independent
over \(E\) by evaluation at \(1,\omega\), and the space of linear
maps has dimension two over \(E\). The \(a_0\)-term cancels in~\eqref{eq:trace-test}. The remaining coefficient of \(u^5\) inside
the trace is
\(a_1(\lambda-\nu{(\lambda/\nu)}^5)\). Since
\(\lambda/\nu\notin k\), the factor in parentheses is nonzero.
As \(u^5\) ranges through \(E\), the trace pairing forces \(a_1=0\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}\textup{(1)}]
Applying Lemma~\ref{lem:tensor} to the two normalized maps shows that
\(\epsilon h_A\) and \(\epsilon h_B+U\) are field multiplications.
Both are self-adjoint for the trace pairing. Taking their difference
and using~\eqref{eq:link} gives \(\partial U=0\).
The converse is Lemma~\ref{lem:lift}. The map
\(\partial\colon\End_k(E)\to\Alt^2_k(E,k)\) has a four-dimensional
domain and a one-dimensional target. It is onto by~\eqref{eq:test-f}. Each fiber has \(5^3=125\) elements, and
\(\partial(af)(1,\omega)=2a\) distinguishes the five representatives.
\end{proof}

\section{Central idempotents and stabilizers}\label{sec:idem}

Fix an arbitrary \(F\) for the ring construction. The inertia groups
in Hertweck's program~\cite[Remark~4.2]{Hertweck2004} enter here
through the stabilizers of rational idempotents on each factor.
The fifth-power relation bounds their images in \(X\), so that
we can choose a multiplier separately on each proper image.
We give the idempotents directly from the commutator in~\eqref{eq:C}. This
also gives a formula for a unit needed when two stabilizers project
onto the same line. No character table is required.

\subsection{Fourier sums on a factor}
Let \(C=C_\ell\), and take duals of \(V,W\) over \(\F_\ell\).
For \(\phi\in W^*\) let
\[
 R_\phi=\{r\in V:\ \phi(b_C(r,v))=0\ \text{for every }v\in V\},
 \qquad H_\phi=R_\phi\times W\ \le C .
\]
The group \(H_\phi\) is normal since it contains \(C'\).
Fix the additive character \(\chi(t)=\exp(2\pi\mathrm{i}t/\ell)\)
of \(\F_\ell\), using any integer representative for \(t\).
For \(\theta\in R_\phi^*\) put
\begin{equation}\label{eq:fourier}
 p_{\phi,\theta}=
 \frac{1}{|R_\phi||W|}
 \sum_{\substack{r\in R_\phi\\w\in W}}
      \chi(-\theta(r)-\phi(w))\,(r,w)\quad\in\C C.
\end{equation}

\begin{lemma}\label{lem:fourier}
The elements~\eqref{eq:fourier} form a partition of \(1\) by nonzero
orthogonal central idempotents of \(\C C\). Summing over each orbit
of
\[
             (\phi,\theta)\longmapsto(c\phi,c\theta),
                  \qquad c\in\F_\ell^\times ,
\]
gives a partition by central idempotents of \(\Q C\) with
denominators dividing \(|C|\). The orbit of \((0,0)\) gives
\(\avg C\).
\end{lemma}
\begin{proof}
On \(H_\phi\) the function \((r,w)\mapsto\chi(\theta(r)+\phi(w))\)
is a homomorphism because \(\phi\) kills the extra term in~\eqref{eq:C}. Conjugation by \((v,w')\) adds \(b_C(v,r)\) to the
central coordinate and leaves the function invariant. Thus
\(p_{\phi,\theta}\) is central, and multiplication by any element of
\(H_\phi\) acts on it by the displayed character. Averaging gives
idempotence. The coefficient of \(1\) is positive.
Different \(\phi\)'s give orthogonality by the action of \(W\),
and for fixed \(\phi\) different \(\theta\)'s give orthogonality by
the action of \(H_\phi\).

The sum of a nontrivial character over a finite group vanishes,
since translation multiplies that sum by a value different from one.
Summing first over \(\theta\) therefore leaves
\(|W|^{-1}\sum_w\chi(-\phi(w))(0,w)\), and then summing over \(\phi\)
leaves \(1\). For \(c\ne0\), \(R_{c\phi}=R_\phi\).
Every nonzero pair has a free scalar orbit. Its coefficient sums use
\(\sum_{c\ne0}\chi(ct)\), equal to \(\ell-1\) for \(t=0\) and
\(-1\) otherwise. This proves the denominator assertion, including
the separate case \(p_{0,0}=\avg C\).
\end{proof}

\subsection{Partitioning each orbit}
The action of \(Q\) on \(V,W\) carries \(R_\phi\) to \(R_{q\phi}\)
for \(q\in Q\), with \(q\phi=\phi\circ q^{-1}\). It permutes the
idempotents of Lemma~\ref{lem:fourier} by the corresponding action on
labels. The scalar orbits in that lemma give the \emph{rational}
idempotents. We now take orbits of these sums under \(Q\).
If \(q\) fixes a rational idempotent, it fixes each of its Fourier
terms. Indeed, if \(q\) takes a nonzero label to
its scalar multiple by \(c\), then \(c^{|q|}=1\) because the two
actions commute. Since \(5\nmid\ell-1\), this forces \(c=1\).

Fix such a \(Q\)-orbit \(\mathcal O\), take a member \(e'\), and put
\begin{equation}\label{eq:line}
             L=\{z\in E: Z(z)\cdot e'=e'\}.
\end{equation}
This is a \(k\)-subspace. It is constant on \(\mathcal O\) because
\(Z(E)\) is central in \(Q\).

\begin{lemma}\label{lem:L}
Except on the orbit of \(\avg C\), the space \(L\) is zero or a line.
Every \(q\) stabilizing \(e'\) satisfies \(x(q)\in L\).
\end{lemma}
\begin{proof}
Fix a nonzero label in the idempotent and suppose that every
element of the center of the acting group fixes it.
If \(\phi\ne0\), this forces invariance of \(\phi\) on \(W\).
The operators \(Z(z)\) on \(W\) include multiplication by
\(\zeta\). Invariance gives \(\phi((\zeta-1)w)=0\) for all
\(w\), a contradiction since the multiplier is invertible.
For \(\phi=0,\theta\ne0\) one has \(R_\phi=V\), and the same argument
applies on a summand of \(V\) where \(\theta\) is nonzero.
Hence \(L\) is proper in both cases. The fifth power of any element
of the stabilizer still fixes the label. Since \(q^5=Z(x(q))\),
the image of the stabilizer lies in the indicated subspace.
\end{proof}

Let \(Q_L=x^{-1}(L)\le Q\). It is normal and contains the stabilizer
of \(e'\). Denote by \(e_0\) the sum of the distinct members of
\(Q_L\cdot e'\), and put
\begin{equation}\label{eq:blocks}
 e_u=q\cdot e_0\quad (u=x(q)+L\in X/L),\qquad
 e_*=\sum_{u\in X/L}e_u=\sum_{e''\in\mathcal O}e''.
\end{equation}
The \(Q_L\)-orbits are disjoint and indexed exactly by \(X/L\).
Indeed two translates sharing a member differ by \(Q_L\), since it contains
the stabilizer. Thus \(e_u\) is well defined. On the trivial orbit
put \(L=X\) and \(e_0=e_*=\avg C\). Each orbit has its own notation
\(L,e_u,e_*\). By construction every \(Z(z)\) preserves each \(e_u\),
even when it permutes members of the sum.

The \(e_u\) are central in the algebra of \(N\) after inverting
\(\ell\). In both \(G_F\) and \(G\), an element \(s\in P\) sends
\(e_u\) to \(e_{u+x(s)}\), since \(\tau_F\) leaves \(x\) unchanged.
In particular \(e_*\) is central in both group algebras. The only
such orbit sum with nonzero augmentation is \(\avg C\), as follows
by multiplying by \(\avg C\).

\section{\texorpdfstring{T\kern0.04em w}{Tw}o isomorphisms after inverting one prime}\label{sec:local}

For \(i=A,B\) put \(R_i=\Z[1/\ell_i]\). Denote by \(b_z\) the
automorphism of \(N\) acting by \(Z(z)\) on \(B\) and trivially on
\(A\), and use the same notation for its linear extension. It fixes
all the idempotents \(e_u\) of either factor wherever defined. For
each proper \(L\) in Lemma~\ref{lem:L} put
\begin{equation}\label{eq:d}
 \begin{aligned}
 c_L&=
 \begin{cases}
   0& L=0,\\
   F(x)/x& 0\ne x\in L,\ \dim_k L=1 ,
 \end{cases}\\
 d_L(u)&=c_L\tilde u-F(\tilde u)\quad(u\in X/L),
 \end{aligned}
\end{equation}
where \(\tilde u\) is a lift of \(u\) to \(X\).
Linearity makes both definitions independent of the choices. The
identity responsible for the change of action is
\begin{equation}\label{eq:cross}
             d_L(u+x)+F(x)=d_L(u)+c_L x.
\end{equation}

\begin{proposition}\label{prop:local}
There are augmentation-preserving isomorphisms
\(\calF_i\colon R_i G_F\xrightarrow{\sim}R_i G\) given on each
nontrivial orbit sum for factor \(i\) by
\begin{equation}\label{eq:local}
 \begin{aligned}
 \calF_i(ae_*)&=\sum_{u\in X/L} b_{d_L(u)}(a)e_u
                                        &&(a\in R_i N),\\
 \calF_i(se_*)&=\delta_{c_L}(s)e_*       &&(s\in P).
 \end{aligned}
\end{equation}
On the trivial orbit the coefficient map is the identity, and the
maps on \(P\) are \(\alpha_F\) for \(i=A\) and \(\id\) for \(i=B\).
Over \(\Q\) both maps fix all the \(e_u\) of both partitions.
\end{proposition}
\begin{proof}
The coefficient map on a nontrivial summand has inverse obtained by
replacing \(d_L\) by \(-d_L\). Indeed, the \(e_u\) are central and
orthogonal in \(R_i N\), and every \(b_z\) fixes them. Thus the image
of each component depends only on that component, independently of
the coefficient representative. The map on \(P\) is induced by a
group automorphism fixing \(x\).

To verify the crossed relation, take \(s\) over \(x\) and \(a e_u\)
in the source coefficient algebra. Conjugation by \(s\) sends the
index to \(u+x\). On \(A\) the two actions agree, as
\(\pi_A\delta_{c_L}(s)=\pi_A(s)\). On \(B\) the total additional
index for \(Z\) is \(F(x)+d_L(u+x)\) in the source followed by
the coefficient map. In the other order it is \(d_L(u)+c_L x\)
by~\eqref{eq:single}. Equation~\eqref{eq:cross} proves
\[
 \calF_i\big(s(ae_u)s^{-1}\big)
 =\delta_{c_L}(s)\calF_i(ae_u){\delta_{c_L}(s)}^{-1},
\]
where the left product inside \(\calF_i\) is in \(R_i G_F\).
Thus~\eqref{eq:local} is multiplicative. It is bijective because
the summands \((R_i N)e_*s\), \(s\in P\), form a direct sum and are
permuted by an invertible coefficient map and a permutation of \(P\).

On \(\avg A\) the coefficients from \(A\) act trivially and
\(\pi_B\alpha_F=\tau_F\pi_B\). On \(\avg B\) the twist disappears.
These observations prove the two trivial-orbit formulas and
bijectivity there. They also give preservation of augmentation,
since all other summands have augmentation zero. Finally each
\(b_z\) fixes the \(e_u\) in both factors. Summing over all the
blocks proves the last assertion.
\end{proof}

The definition of \(\calF_B\) requires inverting only \(199\),
so the map is defined over the localization at every other prime.
At the excluded prime we have
\(\calF_A\), and at \(5\) we have both maps. Hertweck's semilocal
argument requires that the two maps agree over the rationals up to
inner conjugation~\cite[Proposition~1.6]{Hertweck2004}. To descend
to \(\Z\) we prove the sharper comparison
\begin{equation}\label{eq:compare}
 \calF_A=\Ad(w)\calF_B,\qquad w^5=1,\qquad
 w=\prod_{j=1}^{b}(1+n_j),\qquad n_j^2=0
\end{equation}
in the target \(\calA=\Q G\), with a simultaneous bound on the
denominators of products of the \(n_j\).

\section{A unit for the common stabilizer}\label{sec:unit}

Let \(C=C_\ell\) and fix an orbit sum \(e_*\ne\avg C\) with
subspace \(L\). We seek a unit implementing \(Z(z)\) in this summand
for each \(z\in L\), fixed by all of \(Q\). In a corner \(eRe\)
the identity is \(e\), and powers and inverses of its units are
understood with that identity.

\begin{proposition}\label{prop:correction}
There are units \(v_z\in{(\Q C e_*)}^\times\), \(z\in L\), satisfying
\begin{equation}\label{eq:v}
 \begin{gathered}
 v_0=e_*,\qquad v_z v_{z'}=v_{z+z'},\qquad q\cdot v_z=v_z\quad(q\in Q),\\
 v_z(ae_*)v_z^{-1}=(Z(z)\cdot a)e_*\qquad(a\in\Q C).
 \end{gathered}
\end{equation}
For every \(u\in X/L\) the coefficients of \(v_z e_u\) have
denominators dividing \(|C|\).
\end{proposition}

\begin{proof}
If \(L=0\) take \(v_0=e_*\). Otherwise \(L\) is a line.
Each \(Z(z)\) with \(z\in L\) fixes the individual labels
\((\phi,\theta)\) in \(e_*\), by Section~\ref{sec:idem}. We construct
the unit on each \(p=p_{\phi,\theta}\) first.

If \(\phi=0\), then \(R_\phi=V\) and \(\C C p=\C p\) by the
eigenvalue formula in the proof of Lemma~\ref{lem:fourier}.
The identity \(p\) implements the action for every \(z\).
Suppose henceforth that \(\phi\ne0\).
The action of \(Z(z)\) on \(W\) must be trivial for \(z\in L\),
since otherwise its difference from the identity is an invertible
scalar and it cannot preserve \(\phi\). Hence
\(L=\ker\tr(\nu\,\cdot)\). For \(0\ne z\in L\), the scalars on the
two input spaces are reciprocal and neither equals \(1\).
Indeed \(\tr(\lambda z)=\tr(\mu z)=0\) would imply \(z=0\).
It follows that \(Z(z)-1\), acting on \(V\), restricts to a
bijection of the invariant subspace \(R_\phi\). Invariance of
\(\theta\) now gives \(\theta=0\).

\smallskip
\noindent\emph{Matrix units.}
Write \(U=U_\lambda,\ U'=U_\mu\), and use the pairing
\[
                 B_\phi(a,b)=\phi(B_0(a,b)),\qquad
                    a\in U,\quad b\in U'.
\]
Its left and right radicals \(R_1,R_2\) give
\(R_\phi=R_1\oplus R_2\) by~\eqref{eq:C}.
The induced pairing on \(\bar U=U/R_1,\ \bar U'=U'/R_2\) is perfect.
In particular these spaces have the same size \(m_\phi\) and
\(|V|=|R_\phi|m_\phi^2\). Denote by \(\iota(a),\kappa(b)\) the elements
of \(C\) in the two input subgroups with central coordinate zero.
In \(\C C p\) we may use classes \(a\in\bar U,\ b\in\bar U'\) for
their indices since \(R_\phi\) acts trivially there. Their relation is
\begin{equation}\label{eq:weyl}
 \iota(a)\kappa(b)p
   =\chi(B_\phi(a,b))\,\kappa(b)\iota(a)p.
\end{equation}
Put
\begin{equation}\label{eq:units}
 h_\phi=\frac1{m_\phi}\sum_{b\in\bar U'}\kappa(b)p,\qquad
 E_{a,t}=\iota(a)h_\phi\iota(-t)\qquad (a,t\in\bar U).
\end{equation}
The average is idempotent. For \(a\ne0\), perfection of the pairing
gives \(b\) with \(B_\phi(a,b)\ne0\).
Inserting \(\kappa(b)\) next to \(h_\phi\)
and moving it past \(\iota(a)\) by~\eqref{eq:weyl} gives
\(h_\phi\iota(a)h_\phi=0\). Consequently
\[
 E_{a,t}E_{s,r}=\mathbf{1}_{t=s}E_{a,r},\qquad
                  \sum_{t\in\bar U} E_{t,t}=p .
\]
For the diagonal sum, substituting~\eqref{eq:weyl} into~\eqref{eq:units}
leaves a character sum over \(t\). It vanishes for \(b\ne0\)
and equals \(m_\phi\) for \(b=0\).
The units span the corner, since
\[
 \iota(a)p=\sum_t E_{t+a,t},\qquad
 \kappa(b)p=\sum_t\chi(-B_\phi(t,b))E_{t,t}
\]
and the center \(W\) acts by scalars. These are matrix units of
size \(m_\phi\). Indeed they are nonzero by the multiplication rule
and their sum on the diagonal, and multiplying on the left and
right by diagonal units isolates any chosen coefficient.

\smallskip
\noindent\emph{Permutation and descent.}
Let \(S_z\) be the permutation of \(\bar U\) induced by \(Z(z)\).
Since \(h_\phi\) is fixed, the action on the matrix units sends
\(E_{a,t}\) to \(E_{S_z a,S_z t}\). Thus
\begin{equation}\label{eq:perm}
                 v_{z,p}=\sum_{t\in\bar U} E_{S_z t,t}
\end{equation}
implements this action. The permutation matrices multiply according
to addition of \(z\). Since every cycle has length one or five,
each matrix has determinant one and fifth power equal to the corner
identity \(p\). These two conditions determine the implementing
matrix uniquely. Any two such matrices differ by a scalar whose
fifth and \(m_\phi\)-th powers are both one. This scalar is one
because \(m_\phi\) is a power of \(\ell\).
For \(\phi=0\) retain \(v_{z,p}=p\).

We take \(v_z\) to be the sum of these elements on all Fourier terms
of \(e_*\). Each \(q\in Q\) preserves the two input spaces, carries
their radicals to those for \(q\phi\), and commutes with \(Z(z)\).
Hence it takes \(v_{z,p}\) to \(v_{z,q\cdot p}\), proving
\(Q\)-invariance. For nonzero \(\phi\) the scalar multiples of the
label have the same radicals and the same permutation in~\eqref{eq:perm}.
We can therefore choose common coset representatives for these labels.
Expanding~\eqref{eq:units} in~\eqref{eq:perm}, we see that only
\(p\) involves character values. Its sum over the scalar orbit
is rational by Lemma~\ref{lem:fourier}. The denominator divides
\[
              |W|\,|R_\phi|\,m_\phi=|C|/m_\phi.
\]
For \(\phi=0\) the bound follows from Lemma~\ref{lem:fourier} directly.
Multiplication by \(e_u\) selects a union of whole scalar orbits
and introduces no additional denominator. This proves all assertions.
\end{proof}

\section{Comparison on pairs of orbits}\label{sec:pairs}

To compare the two localized maps we must reconcile the actions on
each common stabilizer. In the construction of Garc\'{\i}a-Lucas,
a cyclic grading and a central unit suffice for a single normal
\(q\)-group~\cite[Theorem~A and Section~4]{GarciaLucas}.
Here the two partitions come from different normal factors. We first
intertwine the actions at one pair of idempotents, then transport
the intertwiner around its orbit. The resulting diagonal product
allows us to apply the elementary factorization and approximation
of~\cite[Lemmas~2.3--2.4]{GarciaLucas}.

Fix an orbit sum for each factor, at least one nontrivial, with
associated spaces \(L_A,L_B\). The finer products
\[
 e_{u,v}=e_{A,u}e_{B,v},
     \qquad (u,v)\in X/L_A\times X/L_B
\]
are nonzero orthogonal central idempotents of \(\Q N\), since
\(\Q N=\Q A\otimes_\Q\Q B\). By~\eqref{eq:blocks}, \(P\) acts by
simultaneous translation. Each orbit of pairs has stabilizer
\[
        P_J=x^{-1}(J)\le P,\qquad J=L_A\cap L_B,
        \qquad [P:P_J]=|X/J|\in\{5,25\}.
\]
Its sum is central in both group algebras and fixed by both
isomorphisms. On the chosen orbit sums write \(\sigma_i\) for the
map on \(P\) and \(d_i\) for the coefficient index from
Proposition~\ref{prop:local}. For a trivial orbit use \(d_i=0\).
Thus \(\sigma_A\) is \(\delta_{c_{L_A}}\) or \(\alpha_F\), and
\(\sigma_B\) is \(\delta_{c_{L_B}}\) or the identity.

\subsection{The initial corner}
In one orbit of pairs choose a base pair \((u_0,v_0)\). Put
\[
              e=e_{u_0,v_0},\qquad
              \Delta=d_A(u_0)-d_B(v_0).
\]
If just one factor has a nontrivial orbit there is only one orbit
of pairs, and we choose the zero pair.

\begin{lemma}\label{lem:corner}
There is a unit \(w_0\in e\calA e\) commuting with \(M\), with
\(w_0^5=e\), such that
\begin{equation}\label{eq:corner}
 \begin{aligned}
  w_0 b_{d_B(v_0)}(a)e w_0^{-1}&=b_{d_A(u_0)}(a)e
                                      &&(a\in\Q N),\\
  w_0\sigma_B(h)e w_0^{-1}&=\sigma_A(h)e &&(h\in P_J).
 \end{aligned}
\end{equation}
It has the form \(m e\), \(m\in M\), or \(m v_z e\) with \(v_z\)
from Proposition~\ref{prop:correction} on the \(B\)-factor and
\(z\in L_B\).
\end{lemma}
\begin{proof}
Every element of \(M\) commutes with \(e\) because its translation
index is zero. The \(v_z\) on the \(B\)-summand commute with \(P\)
by \(Q\)-invariance and with \(e\) by centrality of the coefficient
idempotents. Thus the stated forms give the commutation with \(M\)
and the fifth-power assertion.

\smallskip
\noindent\emph{Only \(A\) has a nontrivial orbit.}
Here \(\Delta=0\) and \(\sigma_B=\id\). We take \(w_0=g_B(c_{L_A})e\).
This unit fixes the coefficient corner because it acts trivially
on \(A\) and the \(B\)-factor is compressed by \(\avg B\).
The second identity follows from \(\sigma_A=\Ad(g_B(c_{L_A}))\).

\smallskip
\noindent\emph{Only \(B\) has a nontrivial orbit.}
Again \(\Delta=0\). We take \(w_0=g_A(c_{L_B})e\), which fixes the
coefficient corner. On \(P_J\), conjugation by
\(g_A(c_{L_B})g_B(c_{L_B})\) agrees with \(\alpha_F\) by~\eqref{eq:double}, since \(F(x)=c_{L_B}x\) on \(J=L_B\).

\smallskip
\noindent\emph{Both orbits are nontrivial and \(J=0\).}
Here \(P_J=M\) and both \(\sigma_i\) are the identity on \(M\).
The unit \(w_0=Z_B(\Delta)e\) acts on coefficients by
\(b_\Delta\), as required.

\smallskip
\noindent\emph{Both orbits are nontrivial and \(J\ne0\).}
Then \(L_A=L_B=J\) is a line and \(\sigma_A=\sigma_B\). For
\(0\ne x_0\in J\) define
\begin{equation}\label{eq:orth}
 k_0=-\frac{\tr(x_0\Delta)}{\tr(x_0^2)}\,x_0,\qquad
              w_0=Z_B(\Delta+k_0)v_{-k_0}e.
\end{equation}
By~\eqref{eq:anis}, \(k_0\) is the unique element of \(J\) with
\(\tr(x(\Delta+k_0))=0\) for every \(x\in J\).
The formula for \(N_x Z_B\) shows that \(Z_B(\Delta+k_0)\) commutes
with \(P_J\). So does \(v_{-k_0}\), and \(\sigma_B(P_J)=P_J\).
On coefficients their joint action is \(b_{\Delta+k_0}b_{-k_0}
=b_\Delta\). This proves~\eqref{eq:corner} in the last case.
\end{proof}

The two factors in~\eqref{eq:orth} play different roles.
The group element restores commutation with the stabilizer.
The permutation unit restores the prescribed action on coefficients.
Of the next two examples, only the second needs a nonidentity
permutation.

\begin{example}\label{ex:line}
A line that occurs in both factors is
\(J=k\omega=\ker\tr(\lambda\,\cdot)\). In each factor take
\(\phi=0\) and a nonzero \(\F_\ell\)-linear functional \(\theta\)
on the index-zero coordinate of \(U_\lambda\), extended by zero.
A scalar different from one on \(U_\lambda\) cannot preserve
\(\theta\), so~\eqref{eq:line} gives exactly \(J\). For \(F=f\)
we have \(c_J=-\omega\). The pair \((1+J,0+J)\) gives
\(\Delta=-2\omega\) and \(\tr(\omega\Delta)=\tr(-4)=2\).
Thus \(Z_B(\Delta)\) fails to commute with \(t((0,1))\), even
after multiplication by \(e\). Indeed the nonidentity factor in
\(D(k)\) translates the support from \(N\) to a disjoint coset.
Formula~\eqref{eq:orth} gives \(k_0=2\omega\). For these linear
characters \(v_{-k_0}\) is the identity of the \(B\)-summand.
For nonzero \(\phi\) the permutation in~\eqref{eq:perm} supplies
the necessary action.
\end{example}

\begin{example}[A nonlinear character]\label{ex:nonlinear}
In each factor take \(\phi(y)=\operatorname{Tr}_{K/\F_\ell}(y_0)\)
for \(y=(y_u)_{u\in E}\in W\), and take \(\theta=0\).
By~\eqref{eq:tensor} the pairing is
\[
 B_\phi(a,b)=\operatorname{Tr}_{K/\F_\ell}
                   \left(\sum_{u\in E} a_u b_{-\lambda u/\mu}\right).
\]
The matching indices form a permutation and the field trace pairing
is perfect. Hence \(R_\phi=0\) and \(m_\phi=\ell^{50}\).
The common stabilizer line is \(J=\ker\tr(\nu\,\cdot)=k(1+\omega)\).
For \(F=f\), \(x_0=1+\omega\) and \((u_0,v_0)=(1+J,0+J)\), we get
\[
 c_J=4+2\omega,\qquad \Delta=4+\omega,\qquad
 \tr(x_0\Delta)=2,\qquad \tr(x_0^2)=1.
\]
Thus \(k_0=3+3\omega\). At \(-k_0\) the exponents in~\eqref{eq:rep}
for \(\lambda,\mu,\nu\) are \(4,1,0\), respectively. The two input
scalars are reciprocal. Multiplication by \(\zeta^4\) moves every
nonzero element of \(\bar U\), so omitting \(v_{-k_0}\) would give
the wrong action on coefficients.
\end{example}

\subsection{\texorpdfstring{T\kern0.04em r}{Tr}ansport and the diagonal product}
We choose representatives \(s\) of \(P/P_J\) above the elements of
a \(k\)-linear complement of \(J\) in \(X\), using \(1\) above zero.
With this choice the linear and quadratic terms in the diagonal
product cancel when summed over the complement. Set
\begin{equation}\label{eq:transport}
 \begin{aligned}
  e_s&=ses^{-1}, & E_*&=\sum_s e_s,\\
  w_s&=\sigma_A(s)w_0{\sigma_B(s)}^{-1}, & w_*&=\sum_s w_s.
 \end{aligned}
\end{equation}

\begin{lemma}\label{lem:transport}
On the summand \(E_*\) the unit \(w_*\) implements
\(\calF_A\calF_B^{-1}\) and \(w_*^5=E_*\).
The elements \(z_s=s^{-1}w_s s\) are commuting units of \(e\calA e\)
with
\begin{equation}\label{eq:product}
                          \prod_s z_s=e.
\end{equation}
\end{lemma}
\begin{proof}
Both \(\sigma_i(s)\) carry \(e\) to \(e_s\). Thus \(w_s\) lies in
the \(e_s\)-corner and has inverse
\(\sigma_B(s)w_0^{-1}{\sigma_A(s)}^{-1}\) there. Replacing \(s\) by
\(sh\), \(h\in P_J\), inserts
\(\sigma_A(h)w_0{\sigma_B(h)}^{-1}=w_0\) by~\eqref{eq:corner}.
Thus the transport depends only on the coset, so
\(w_{ts}=\sigma_A(t)w_s{\sigma_B(t)}^{-1}\) for \(t\in P\).
Left multiplication merely permutes the cosets. Summing the last
identity therefore gives the intertwining on \(P\).
On the coefficient algebra, every element supported on \(e_s\)
has the form \(s(ae)s^{-1}\) in the source with \(a\in\Q N\).
Applying the two maps to this expression transports the first
identity of~\eqref{eq:corner} to \(e_s\). Together these facts
prove the comparison on \(E_*\).

The transported diagonal entries are
\begin{equation}\label{eq:diagonal}
 z_s=(s^{-1}\sigma_A(s))\,w_0\,{(s^{-1}\sigma_B(s))}^{-1}.
\end{equation}
The two parenthesized elements lie in \(M\), commute with \(w_0\)
and \(e\), and have fifth power one. This proves commutativity of
all \(z_s\) and \(z_s^5=e\), hence \(w_*^5=E_*\).
By~\eqref{eq:single} and~\eqref{eq:twists}, the additive coordinates
of each parenthesized element are polynomials of degree at most two
in the \(k\)-coordinates of \(x(s)\). Their sums vanish on our
complement of dimension one or two. Indeed
\(\sum_{t\in k}1=\sum_{t\in k}t=\sum_{t\in k}t^2=0\) in \(k\),
and in two variables the sum of a monomial separates.
The remaining factor in the product is \(w_0^{|X/J|}=e\).
This gives~\eqref{eq:product}.
\end{proof}

\section{Factorization in the rational group algebra}\label{sec:factor}

\subsection{The summand of the quotient group}
The one pair omitted above consists of the two trivial orbits.
Multiplication by \(\avg N=\avg A\avg B\) identifies \(\Q P\)
with \(\calA\avg N\). The inverse is the projection induced by
\(G\to P\), since \(n\avg N=\avg N\) for \(n\in N\).
Here the two local maps reduce to \(\alpha_F\) and the identity.
Put \(Z_0=\Zd(E)\). We take one nonzero \(k\)-linear form
\(\vartheta\colon E\to k\) for each of the six kernel lines and put
\[
             e_\vartheta=
             \avg{\Zd(\ker\vartheta)}-\avg{Z_0}.
\]
These idempotents together with \(\avg{Z_0}\) form an orthogonal
central partition of one in \(\Q P\). Indeed the product of two
different line averages is \(\avg{Z_0}\), and every nonzero vector
of \(E\) lies on just one line. Counting the coefficients at zero
and away from zero gives the sum assertion.

On \(\avg{Z_0}\) the translation \(\alpha_F\) is trivial. For each
\(\vartheta\) there is a unique \(c_\vartheta\in E\) such that
\begin{equation}\label{eq:theta}
          \vartheta(c_\vartheta x)=\vartheta(F(x))
                                     \qquad(x\in E).
\end{equation}
In fact \(c\mapsto(x\mapsto\vartheta(cx))\) is injective between
two-dimensional \(k\)-spaces. An element of \(\Zd(\ker\vartheta)\)
acts as one on \(e_\vartheta\). Hence, by~\eqref{eq:double},
\begin{equation}\label{eq:wP}
 \begin{gathered}
 w_P=\avg{Z_0}+
          \sum_{\vartheta} g_A(c_\vartheta)g_B(c_\vartheta)e_\vartheta
       \quad\in{(\Z[1/5]P)}^\times,\\
 \Ad(w_P)=\alpha_F,\qquad w_P^5=1 .
 \end{gathered}
\end{equation}

There is a diagonal product identity here as well. If
\(c=c_\vartheta=0\) there is nothing to factor. Otherwise put
\(g=g_A(c)g_B(c)\), choose \(z_0\) with \(\vartheta(z_0)=1\),
and write \(z=\Zd(z_0)\). Define
\begin{equation}\label{eq:small}
        e_j=e_\vartheta\,\avg{\langle g z^{-j}\rangle}
                         \qquad(j\in k).
\end{equation}
On \(e_\vartheta\), the average of \(\langle z\rangle\) vanishes,
since this subgroup complements \(\Zd(\ker\vartheta)\) in \(Z_0\).
For distinct \(j,j'\) the two cyclic subgroups in~\eqref{eq:small}
commute and together contain \(z\), proving orthogonality.
Expanding the five averages and summing over \(j\) kills every
term with a nonzero power of \(g\) and gives \(\sum_j e_j=e_\vartheta\).
We have \(g e_j=z^j e_j\), and
\[
        t(v)g {t(v)}^{-1}=g\Zd(-c\bar v).
\]
The last equality follows from the cancellation of the two
\(D\)-coordinates in \(T_{\bar v}\). Hence conjugation translates
\(j\) by \(\vartheta(c\bar v)\). As the multiplier is nonzero, the
translation parameter runs through the whole field, so the action on
the five idempotents is transitive. Transport to the \(e_0\)-corner
gives entries \(z^j e_0\), whose product is \(e_0\). When these
calculations are used in \(\calA\), every corner idempotent in this
paragraph is multiplied by \(\avg N\).

\subsection{\texorpdfstring{F\kern0.04em r}{Fr}om diagonal entries to square-zero factors}
Garc\'{\i}a-Lucas uses the six transvections in Whitehead's identity
for cyclically permuted idempotents~\cite[Lemma~2.4]{GarciaLucas}.
We record the calculation for the commuting entries of our orbits
of sizes \(5\) and \(25\), keeping track of the support of each
factor. It applies also when the corner algebra is noncommutative.

\begin{lemma}\label{lem:matrix}
Let \(R\) be a unital algebra, \(e\) an idempotent and
\({(s_i)}_{1\le i\le m}\) units with \(s_1=1\) such that
\(e_i=s_i e s_i^{-1}\) are mutually orthogonal. Write \(E_*=\sum_i e_i\).
If \(z_i\in{(eRe)}^\times\) commute and \(\prod_i z_i=e\), then
\[
               1-E_*+\sum_i s_i z_i s_i^{-1}
\]
is a product of units \(1+n\), each \(n=s_i a s_j^{-1}\)
for \(i\ne j\) and \(a\) equal to a signed element of the subgroup
generated by the \(z_i\) in \({(eRe)}^\times\). In particular
\(n=e_i n e_j\) and \(n^2=0\).
\end{lemma}
\begin{proof}
The mutually inverse maps
\[
 \begin{aligned}
 E_* R E_*&\longrightarrow M_m(eRe),&
 b&\longmapsto {(e s_i^{-1} b s_j e)}_{ij},\\
 M_m(eRe)&\longrightarrow E_* R E_*,&
 (a_{ij})&\longmapsto\sum_{i,j}s_i a_{ij}s_j^{-1}
 \end{aligned}
\]
respect multiplication because \(e s_j^{-1}s_i e\) equals \(e\)
for \(i=j\) and zero otherwise. For each \(i>1\) place \(z_i\)
in position \(i\) and \(z_i^{-1}\) in position \(1\), leaving the
other diagonal entries equal to \(e\). Multiplying these matrices
gives the desired diagonal by commutativity and the product identity.
In the ordered positions \((i,1)\), let \(E_{ab}(x)\) denote the
matrix with entry \(x\) in position \((a,b)\) and zeros elsewhere.
The following ordered multiplication uses only a unit and its
inverse, so it is valid over a noncommutative corner as well.
\begin{equation}\label{eq:elementary}
 \begin{aligned}
 W(z)&=(I+E_{12}(z))(I-E_{21}(z^{-1}))(I+E_{12}(z))
       =\begin{pmatrix}0&z\\-z^{-1}&0\end{pmatrix},\\
 W(z)W(-e)&=\diag(z,z^{-1}).
 \end{aligned}
\end{equation}
Extending each transvection by the identity in all other positions
and off \(E_*\) gives the asserted factors.
\end{proof}

Define
\begin{equation}\label{eq:w}
           w=w_P\avg N+\sum_* w_* ,
\end{equation}
where the sum is over all simultaneous orbits in
Section~\ref{sec:pairs}, including all choices of the two original
orbit sums except \((\avg A,\avg B)\). The supports are orthogonal
central idempotents adding to one. Lemma~\ref{lem:transport} and~\eqref{eq:wP}
give \(w^5=1\) and the comparison in~\eqref{eq:compare}.
Lemma~\ref{lem:matrix} applied first to~\eqref{eq:product} and then
to the quotient blocks in~\eqref{eq:small} gives the factorization
in~\eqref{eq:compare}. Within each two-by-two calculation the factors
occur in the order of~\eqref{eq:elementary}.

\subsection{A common denominator for all products}
The supports in Lemma~\ref{lem:matrix} give one denominator for
arbitrary words in the \(n_j\), including repetitions in any order.
In the proof of~\cite[Lemma~2.3]{GarciaLucas}, the precision depends
on the number of elementary factors. The bound below removes that
dependence for this family.
Write \(\Lambda=\Z G\).

\begin{proposition}\label{prop:denom}
The unital \(\Z\)-subalgebra \(\Omega\subseteq\calA\) generated by
the \(n_j\) just constructed satisfies
\[
       \Omega\subseteq (5^3|N|)^{-1}\Lambda
                \subseteq |G|^{-1}\Lambda .
\]
\end{proposition}
\begin{proof}
First consider a single matrix corner of Lemma~\ref{lem:matrix}.
If \(\mathcal D\) is the subgroup generated by the transported
entries \(z_i\), the product of two terms
\(s_i a s_j^{-1}\) and \(s_k b s_l^{-1}\), with \(a,b\in\mathcal D\),
is zero for \(j\ne k\) and \(s_i(ab)s_l^{-1}\) otherwise.
Products from different central summands vanish. Thus every nonempty
word in the \(n_j\) is zero or a single such term up to sign.
Since the \(s_i\) are group elements, multiplication on either side
by a transporting element merely permutes coefficients. It therefore
suffices to bound the denominators in \(\mathcal D\).

On a pair orbit,~\eqref{eq:diagonal} and Lemma~\ref{lem:corner}
place \(\mathcal D\) in the group of elements \(me\), \(m\in M\),
or, in the common-line case, in the group
\[
         \{m v_z e:m\in M,\ z\in L_B\}.
\]
Closure in the latter case uses \(v_z v_{z'}=v_{z+z'}\) and the
commutation with \(M\). The idempotent \(e\) is the product of
one idempotent from each factor. Lemma~\ref{lem:fourier} and
Proposition~\ref{prop:correction} bound the denominators in
\(e_{A,u_0}\) and \(v_z e_{B,v_0}\) by divisors of \(|A|\) and
\(|B|\), respectively. Thus the resulting denominator divides
\(|N|\), also when no \(v_z\) is needed.

On a corner from~\eqref{eq:small} the group consists of elements
\(z^j e_0\avg N\). The denominator of \(e_0\) divides \(25\cdot5\).
Indeed, the two averages defining \(e_\vartheta\) have common
denominator 25, and the cyclic average contributes at most one
further factor of five. The resulting denominator divides \(5^3|N|\),
which divides \(|G|\). The empty word is \(1\).
Taking integral linear combinations completes
the proof.
\end{proof}

\section{Integral descent by the Chinese remainder theorem}\label{sec:crt}

For a prime \(p\) let \(\Z_{(p)}\) be the rational numbers with
denominator prime to \(p\), and write \(\Lambda_{(p)}=\Z_{(p)}G\).
Inside \(\calA\) we have \(\Lambda=\bigcap_p\Lambda_{(p)}\), as
is seen in the group basis. The same equality for units follows
by applying it to an element and its inverse.

Precision 150 suffices for the entire ordered product and its inverse.
Proposition~\ref{prop:denom} gives a common denominator for every
coefficient in the expansion obtained by the substitution
\(1+n_j\mapsto1+d_a n_j\). This is the single-scalar approximation
of Garc\'{\i}a-Lucas~\cite[Theorem~A and Lemmas~2.3--2.4]{GarciaLucas}.
For the integral isomorphism we set \(L=\calF_B(\Z G_F)\), \(\Gamma=\Z G\),
\(p=199\) and \(W=w\). Proposition~\ref{prop:local}
and~\eqref{eq:compare} give the two local equalities in his Lemma~2.3,
\[
 L[1/p]=\Gamma[1/p],\qquad W L_{(p)} W^{-1}=\Gamma_{(p)} ,
\]
with \(W\) a product of elementary units. We give the argument with
a variable exceptional prime so that it applies to both
\textup{(2)} and \textup{(3)} of Theorem~\ref{thm:main}.

\begin{lemma}\label{lem:crt}
Take \(S=\{5,149,199\}\), an exceptional prime \(r\in S\), and
an integer \(a\ge150\). Let \(d_a=d_a(r)\) be the least nonnegative solution
modulo \(\prod_{p\in S}p^a\) of
\begin{equation}\label{eq:crt}
 d_a\equiv1\pmod{r^a},\qquad
 d_a\equiv0\pmod{p^a}\qquad(p\in S\setminus\{r\}).
\end{equation}
With the factors of~\eqref{eq:compare} in the given order, put
\begin{equation}\label{eq:u}
 u_a=u_a(r)=\prod_{j=1}^{b}(1+d_a n_j),\qquad
 u_a^{-1}=(1-d_a n_b)\cdots(1-d_a n_1).
\end{equation}
Then
\begin{equation}\label{eq:approx}
 u_a\in\Lambda_{(p)}^\times\quad(p\ne r),\qquad
 u_a w^{-1}\in\Lambda_{(r)}^\times .
\end{equation}
\end{lemma}
\begin{proof}
Explicitly \(d_a=M_r t\), where \(M_r=\prod_{p\in S\setminus\{r\}}p^a\)
and \(0\le t<r^a\) is the inverse of \(M_r\) modulo \(r^a\).
Such an inverse exists by coprimality. For a central indeterminate
\(T\), put
\[
       U(T)=\prod_{j=1}^{b}(1+T n_j)\in\Omega[T].
\]
Since \(n_j^2=0\), reversing the factors and negating the square-zero
terms gives a polynomial inverse with coefficients in the same
algebra. Thus \(U(0)=1,\ U(1)=w\) and \(w^{-1}\in\Omega\).
We can therefore compare both polynomials with their values at
zero and at one without increasing the denominator bound. We obtain
\begin{align*}
 U(d_a)-1,\quad {U(d_a)}^{-1}-1&\in d_a\Omega,\\
 U(d_a)w^{-1}-1,\quad w {U(d_a)}^{-1}-1&\in(d_a-1)\Omega .
\end{align*}
For \(p\in S\), Proposition~\ref{prop:denom} gives
\(p^a\Omega\subseteq\Lambda_{(p)}\), since the largest prime
exponent in \(|G|\) is \(150\). Outside \(S\), already
\(\Omega\subseteq\Lambda_{(p)}\). Equation~\eqref{eq:crt} now
gives~\eqref{eq:approx} for the elements and their indicated inverses.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}\textup{(2)}]
The exceptional prime is now \(r=199\). At \(p\ne199\),
Proposition~\ref{prop:local} identifies \(\Z_{(p)}G_F\) with
\(\Lambda_{(p)}\) by \(\calF_B\). Lemma~\ref{lem:crt} shows that
conjugation by \(u_a\) preserves the target there. At \(199\) we have
\[
       \Ad(u_a)\calF_B=\Ad(u_a w^{-1})\calF_A ,
\]
which maps \(\Z_{(199)}G_F\) onto \(\Lambda_{(199)}\) by the
second assertion of the lemma. The same rational isomorphism thus
works at every prime. Intersecting its local images gives
\(\Ad(u_a)\calF_B(\Z G_F)=\Z G\). Rational inner conjugation
preserves augmentation, as does \(\calF_B\). In particular
\begin{equation}\label{eq:integral}
 \Z H\xrightarrow{\ \sim\ }\Z G,\qquad
 h\longmapsto u_{150}(199)\,\calF_B(h)\,{u_{150}(199)}^{-1}
                  \qquad(F=f)
\end{equation}
is the required integral isomorphism.
\end{proof}

\subsection{The lattice measured by the comparison}
Hertweck's Proposition~1.6~\cite{Hertweck2004} gives compatible
isomorphisms over semilocal bases. For the integral order here
one can exhibit a generator over \(\Z G\) that works at all primes
at once. Let \(w_p=1\) for \(p\ne199\) and \(w_{199}=w\).
The rational left lattice determined by these local maps is
\[
 I=\{y\in\calA:y\in\Lambda_{(p)}w_p\ \text{for every prime }p\}.
\]
It is stable on the right by \(\calF_B(\Z G_F)\) because
\(w\calF_B(h)=\calF_A(h)w\). For \(u=u_{150}(199)\) the equalities
\(\Lambda_{(p)}u=\Lambda_{(p)}w_p\) of Lemma~\ref{lem:crt} give
\(I=\Lambda u\). Indeed, right multiplication by the inverse of the
proposed generator reduces the intersection to the integral group
ring. Equivalently, the tuple \({(w_p)}_p\) belongs to the identity
double coset under left multiplication by local units and right
multiplication by one rational unit. The same equalities hold after
completion.

There is also a stable matrix identity behind the factorization.
For \(n=e_i n e_j\) as in Lemma~\ref{lem:matrix}, put \(p_0=e_i\).
Then \(p_0n=n,\ np_0=0\), and direct multiplication gives
\[
 \diag(1+n,1)=[I_2+E_{12}(p_0),\,I_2+E_{21}(n)].
\]
Thus \(\diag(w,1)\) is elementary. The single-scalar construction
of~\cite[Lemma~2.3]{GarciaLucas}, with the uniform precision
in~\eqref{eq:u}, gives the generator of \(I\) directly in rank one.
This argument requires no appeal to Jacobinski cancellation.

\subsection{Choices in the formulas}
The following conventions specify one ordered product.
Field elements are ordered by their coordinates in the displayed
bases, using least nonnegative residues. Tuples are ordered
lexicographically. The coordinate bases occur in the order displayed,
with the basis vectors of \(U_\rho\) in increasing order of \(u\).
We compare subspaces by their sorted lists of elements and
functionals by their lists of values on the ordered domain.

We use the first member of each orbit, the first available complement
and the first available lift. For each kernel line we use the first
nonzero functional having that kernel. When only one factor has a
nontrivial orbit, the base pair is the zero pair as before.
The diagonal begins with the base entry. The remaining entries
follow in increasing order of their representatives. Each successive
entry contributes the six transvections of~\eqref{eq:elementary} in
the displayed order. Products from distinct central summands commute.
These conventions and~\eqref{eq:crt} specify the maps without listing
the coefficients of a group basis.

\section{Normalizing units and central Picard classes}\label{sec:pic}

\subsection{The obstruction to a normalizing unit}\label{sec:normalizer}
Neither map in Section~\ref{sec:local} requires a unit in \(\Z P\)
inducing \(\alpha\) on \(P\). The odd-order normalizer theorem of
Jackowski and Marciniak~\cite[Theorem~3.4]{JM} explains why no such
unit exists. We include the argument because it isolates the role
of parity. The first step is Krempa's anti-involution argument for
the innerness of the square~\cite[Theorem~3.2]{JM},
also recorded in~\cite[Lemma~17.1]{Hertweck2004}.

\begin{proposition}\label{prop:normal}
Let \(J\) be a finite group of odd order. A unit of \(\Z J\)
normalizing \(J\) induces an inner group automorphism of \(J\).
\end{proposition}
\begin{proof}
Let \(u\) induce \(\sigma\), and let \(*\) be the linear
anti-involution extending inversion on \(J\). From
\(us=\sigma(s)u\) we get \(s u^*=u^*\sigma(s)\) by applying
\(*\) to the equality for \(s^{-1}\). Thus \(u^*u\) is central,
so \(u^*\) commutes with \(u\). The unit \(v=u{(u^*)}^{-1}\)
induces \(\sigma^2\) and satisfies \(v^*v=1\). Its coefficients
are integers whose squares sum to the coefficient of \(1\) in
\(v^*v\), namely one. Hence \(v=\pm t\) for some \(t\in J\).

Conjugation by \(u\) fixes every class sum, so \(\sigma\) is
class-preserving. If its order were even, some power would be a
class-preserving involution. Each class has odd cardinality, so the
involution would fix a point in every class. Its fixed subgroup
would therefore meet every class, so its conjugates would cover the
group. Yet a proper subgroup \(K<J\) has at most \([J:K]\) conjugates.
They all contain the identity, so their union has at most
\(1+[J:K](|K|-1)<|J|\) elements. This excludes the involution.
Thus \(\sigma\) is a power of its inner square.
\end{proof}

\subsection{The class on the quotient}
For a ring \(R\) let \(\Picent(R)\) denote the group, under tensor
product over \(R\), of isomorphism classes of invertible bimodules
on which the two actions of the center agree. For an automorphism
\(\beta\) fixing \(Z(R)\) pointwise, let \(R_\beta\) denote the
regular left module with \(x\cdot a=x\beta(a)\) on the right.
The map
\[
 R_\beta\otimes_R R_\gamma\longrightarrow R_{\beta\gamma},
             \qquad x\otimes y\longmapsto x\beta(y)
\]
is an isomorphism with inverse \(z\mapsto z\otimes1\). In particular
\(R_\beta\) is invertible. A left module isomorphism from \(R_\beta\)
to \(R\) is right multiplication by a unit \(v\). Right linearity
is equivalent to \(\beta(a)v=va\) for all \(a\). Thus its class is
trivial exactly when \(\beta\) is inner by a unit of \(R\).

Keating~\cite{Keating} used outer automorphisms of finite groups of
prime-power order to obtain nontrivial Picard classes that remain
nontrivial at the underlying prime. Here we first identify such a
class on the quotient. We then lift it to the common group ring by
changing the exceptional prime in the approximation.

For the rest of the proof set \(F=f\). The automorphism \(\alpha\)
of \(P\) fixes the center of each of the indicated group rings of \(P\),
because a central element has coefficients constant on conjugacy
classes. Hence it defines a central Picard class on the quotient.
We will detect the class on \(\Z G\) by projecting back to this one.

Coleman's modular theorem~\cite[Theorem~1]{Coleman} concerns a field
of characteristic \(p\). We give the orbit argument directly over the
\(5\)-adic integers. For the history of the Ward--Coleman lemma over
more general coefficient rings see~\cite[p.~138]{Hertweck2004}.

\begin{lemma}\label{lem:baseclass}
The class of \(\alpha\) has order five over \(\Z P\) and over
\(\Z_5 P\). It is trivial over \(\Z_p P\) for \(p\ne5\).
\end{lemma}
\begin{proof}
The relation \(\alpha^5=1\) bounds the order. At \(5\) we adapt
the orbit argument of Coleman's lemma~\cite{Coleman}. If a unit \(u\)
of \(\Z_5 P\) implemented \(\alpha\), then
\(\alpha(s)u s^{-1}=u\) for every \(s\). Its coefficients would
be constant on orbits for the action
\[
                       s\cdot t=\alpha(s)t s^{-1}
                             \qquad(s,t\in P).
\]
Every nonsingleton orbit has size divisible by five. Since the
coefficients are constant on each orbit, the absence of a singleton
would make the augmentation of \(u\) divisible by five.
The augmentation is a \(5\)-adic unit, so a singleton must occur.
Its element \(t\) would satisfy
\(\alpha(s)=tst^{-1}\) for every \(s\), contradicting
Section~\ref{sec:base}. This proves nontriviality at \(5\), and
hence over \(\Z\). At every other prime \(w_P\) in~\eqref{eq:wP}
is already a unit.
\end{proof}

\subsection{The lift to the full ring}
\begin{proof}[Proof of Theorem~\ref{thm:main}\textup{(3)}]
We retain \(w\) and the ordered factors of~\eqref{eq:integral}.
Only the exceptional prime changes. We now take \(u=u_{150}(5)\).
We claim that the required element is
\begin{equation}\label{eq:class}
     [\Lambda_\beta]\in\Picent(\Lambda),\qquad
     \beta=\Ad(u)|_\Lambda .
\end{equation}
At \(5\) both \(\calF_A\) and \(\calF_B\) are integral isomorphisms,
so \(w\) normalizes \(\Lambda_{(5)}\) by~\eqref{eq:compare}.
Lemma~\ref{lem:crt} gives \(u=a_5 w\) with
\(a_5\in\Lambda_{(5)}^\times\), and \(u\) is a unit of
\(\Lambda_{(p)}\) for \(p\ne5\). Intersecting gives
\(u\Lambda u^{-1}=\Lambda\). This conjugation fixes the center,
since every central element of \(\Lambda\) is central in \(\calA\).
It is inner over \(\Z_p G\) for \(p\ne5\). Moreover
\[
               u^5=\left(\prod_{j=0}^4 w^j a_5 w^{-j}\right)w^5
                         \in\Lambda_{(5)}^\times .
\]
Here the factors are ordered by increasing \(j\), and \(w^5=1\).
At the other primes \(u^5\) is already a unit. Intersecting for
\(u^5\) and its inverse gives \(u^5\in\Lambda^\times\), so the class
in~\eqref{eq:class} has order dividing five.

Project \(\Q G\to\Q P\) along \(G\to G/N\), denoting images by bars.
The kernel is a two-sided ideal, invariant under rational inner
conjugation. Its intersection with \(\Lambda\) is exactly the kernel
of \(\Z G\to\Z P\), so \(\beta\) induces \(\Ad(\bar u)\) on \(\Z P\).
By~\eqref{eq:w}, \(\bar w=w_P\). The product \(\bar u w_P^{-1}\)
is a unit at \(5\) by Lemma~\ref{lem:crt}. At every other prime
the same lemma and~\eqref{eq:wP} show that both factors are units.
Hence the product is a unit of \(\Z P\), so the induced automorphism
differs from \(\alpha\) by integral inner conjugation. Projection
commutes with completion. If \(\beta\) were inner over \(\Z_5G\),
the image of an implementing unit would give an inner automorphism
on \(\Z_5 P\), contrary to Lemma~\ref{lem:baseclass}.
The integral class and its image at this prime thus have order five.
\end{proof}

The order assertion concerns the bimodule class. The unit \(u\)
in~\eqref{eq:class} need not have order five. Its fifth power is an
integral unit, which makes the fifth tensor power of the bimodule
trivial. The underlying left module of \(\Lambda_\beta\) is already
free. Thus the Picard calculation detects information that the
lattice calculation of Section~\ref{sec:crt} does not.

One can isolate the contribution of the quotient to~\eqref{eq:class}.
Since \(|N|\) divides \(d_{150}(5)\), every scaled factor from a
pair orbit and its inverse are integral by the pair-orbit bound in
Proposition~\ref{prop:denom}. Their product induces an integral
inner automorphism. Thus the scaled factors on the quotient summand
alone, extended by the identity elsewhere, represent the same class.

\section{Scope and finite checks}\label{sec:scope}

\subsection{What the classification counts}
The number five counts the group isomorphism types in~\eqref{eq:family}.
The classification is confined to these twists. It gives neither a
classification of all normalized group bases of \(\Z G\) nor a
minimal order for odd-order counterexamples.

Garc\'{\i}a-Lucas constructs two-prime examples for every pair of
distinct odd primes~\cite[Theorem~A]{GarciaLucas}. Neither normal
factor in the present construction can simply be dropped.
Deleting \(B\) leaves an action independent of \(F\), while deleting
\(A\) lets \(\alpha_F\) on the complement absorb the twist.
At prime-power order, Roggenkamp and Scott's conjugacy theorem for
normalized group bases over \(\Z_p\) gives a positive answer to
the integral isomorphism problem~\cite{RS,RSnil}. The nontrivial
class on \(\Z_5 P\) is consistent with that theorem, since
\(\alpha\) carries the normalized group basis \(P\) to itself.

\subsection{Finite computations}
The accompanying program \texttt{verify.py} uses integer arithmetic
and exact fractions. It encodes \(a+b\omega\) by \(a+5b\) for the
standard representatives. It checks the carries in~\eqref{eq:carry},
the operators on the nine basis directions of \(M\), the finite
fields, the weights in~\eqref{eq:rep} and the complete basis
tensor~\eqref{eq:tensor}. The first table records the sizes of
the tests and the numbers of surviving maps.
\begin{center}
\begin{tabular}{@{}lr@{}}
\toprule
Calculation & Count\\
\midrule
Invertible maps on \(X\), first relation in~\eqref{eq:semi}, label test
  & \(480,\ 48,\ 2\)\\
Generator pairs in the last commutator test & \(31\,250\)\\
Pairs \((c,h)\) tested against the commutator tensor & \(15\,625\)\\
Linear maps \(h\) satisfying~\eqref{eq:trace-test} & \(25\)\\
Sizes of the five fibers of \(\partial\) & \(125\) each\\
Central projectors and subprojectors for \(\Q P\) at \(F=f\) & \(7,\ 30\)\\
\bottomrule
\end{tabular}
\end{center}
The first row records successive necessary conditions on linear
maps. Counting the surviving maps alone cannot count group
isomorphisms, since the actions on the remaining coordinates still
have to be determined.
The program tests the proposed lift for all 625 differences and checks
the five distinct values \(0,2,4,1,3\) of \(\partial(tf)(1,\omega)\)
for \(t=0,1,2,3,4\).

The local and simultaneous orbit checks use \(F=f\). For \(\phi=0\),
\(L\) is the intersection of the kernels of \(\tr(\rho\,\cdot)\)
for the inputs \(\rho=\lambda,\mu\) on which \(\theta\) is nonzero,
by~\eqref{eq:rep}. For \(\phi\ne0\) a line requires \(\theta=0\)
and is exactly \(\ker\tr(\nu\,\cdot)\) by Section~\ref{sec:unit}.
Examples~\ref{ex:line} and~\ref{ex:nonlinear} realize two of the three
lines. A linear character supported on the other input summand
realizes the third. Both tests include \(0\) and \(X\), with one
grid per ordered pair of subspaces except \((X,X)\).
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Lines tested for \(F=f\) & Orbits & Cells & Transports & Corrections\\
\midrule
All six lines & \(159\) & \(3\,135\) & \(78\,375\) & \(24\)\\
Three realizable lines & \(84\) & \(1\,680\) & \(42\,000\) & \(12\)\\
\bottomrule
\end{tabular}
\end{center}
These counts omit Fourier multiplicities. On a common line \(J=kx_0\)
let \(b\) lift the difference of the two indices. Then
\(\tr(x_0\Delta)=-\partial f(x_0,b)\) by~\eqref{eq:d}. The form is
nonzero by~\eqref{eq:test-f}. In dimension two a nonzero alternating
form has zero radical. The kernel obtained by fixing the first
argument is therefore the common line itself, so precisely the four
nonzero differences in \(X/J\) require correction. The program retains
the \(D\)-coordinate and tracks \(v_{-k_0}\) by its action label,
using the fifth-power identity proved in
Proposition~\ref{prop:correction}. Separately it
checks the matching indices and the trace pairing of
Example~\ref{ex:nonlinear}, testing the four nonidentity scalar actions
on every element of each coefficient field against both basis vectors.

The program checks the quotient projectors by integer convolution.
At precision \(150\) it computes \(d_{150}(199)\) and \(d_{150}(5)\)
and tests all three residues for each. For a five-entry block
of~\eqref{eq:small} it multiplies the \(24\) scaled transvections
and forms the reverse product of their inverses over the integral
group ring of a cyclic group of order five. The program checks both
inverse products there. The identities pass to the actual corner by
the homomorphism sending the cyclic generator to \(ze_0\), whose
fifth power is the corner identity. For the primes in \(S\) it also
checks the congruences in the cyclic group ring. At the distinguished
prime the forward and reverse products are congruent to the prescribed
diagonal and its inverse, respectively. At the other two primes both
are congruent to the identity.

These computations do not construct the full group rings, enumerate
all Fourier terms or compute the final integral basis. The proof of
Theorem~\ref{thm:main} is independent of the program.

The manuscript source and program are available in the
\href{https://github.com/zxcipo753/odd-order-counterexamples-integral-group-ring-isomorphism-problem}{companion repository}.

\section*{Formalization}
The accompanying Lean~4 archive
\begin{center}\small\texttt{odd-order-isomorphism-problem-integral-group-rings-lean4-v103.tar.gz}\end{center}
formalizes the sixteen numbered results of this manuscript (Theorem~\ref{thm:main}, eleven lemmas, and four propositions) in Lean~4.35.0 against Mathlib, with independent replay verification using Lean's kernel checker, \texttt{leanchecker-paranoid}, and \texttt{nanoda\_bin} under the standard foundational axioms (\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}). The two numbered examples (Examples~\ref{ex:line} and~\ref{ex:nonlinear}) and unnumbered remarks remain outside the formalization; finite orbit representatives and complements are fixed using classical choice rather than the optional lexicographic convention of Section~\ref{sec:crt}, and no Lean proof depends on \texttt{verify.py}.

\section*{Author contributions and AI disclosure}
Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript and the Lean 4 formalization scope, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, Lean 4 formalization, verification scripting, and manuscript drafting.

\end{document}